\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Five positive terms in information inequalities}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Five Positive Terms in Information Inequalities: A Sharp Threshold and a Four-Variable Reduction},
  pdfkeywords={information inequalities, polymatroids, entropy cone, linear ranks, Ingleton inequality}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\F}{\mathbb F}
\newcommand{\cP}{\mathcal P}
\newcommand{\cE}{\mathcal E}
\newcommand{\cU}{\mathcal U}
\newcommand{\Ing}{\mathsf I}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Five Positive Terms in Information Inequalities\\[2pt]
\large A Sharp Threshold and a Four-Variable Reduction}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
For a homogeneous information inequality $L(h)\ge0$ on $m$ variables,
count the distinct positive coefficients of joint entropies of sizes
$2$ through $m-2$ after collecting terms. We prove that the minimum
count for a non-Shannon inequality is five for every $m\ge4$.
With at most four such terms, validity on polymatroids, on finite
random variables and on subspace ranks over any prescribed field are
equivalent, with no restrictions on the boundary coefficients.
We prove the lower bound by interpolating four sets of an integral
polymatroid. A field of size at least
$\binom{m-1}{\lfloor(m-1)/2\rfloor}$ suffices without scaling.
For four variables we reduce general validity to at most one inequality
whose only positive coefficients occur at the five pairs other than
one prescribed pair. The reduction preserves all five coefficients.
It yields a criterion for increasing just these coordinates to reach
the closed entropy cone, and an example where this requires strictly
less error than reaching the linear rank cone.
\end{abstract}


\section{The two questions}\label{sec:intro}

The Zhang--Yeung inequality has five positive terms when expanded in
joint entropies. Could fewer suffice if one introduced more variables,
allowed arbitrarily many negative terms, or included extra positive
singleton entropies? We show that the answer to all three questions is
no. We then ask how much of the four-variable validity problem survives
at this minimum. One prescribed set of five positive pairs suffices.

\subsection{Which terms count?}
Let $E$ be a set of $m\ge1$ labels. A table $h$ assigns a real number to
each subset, with $h(\varnothing)=0$. We abbreviate unions by
juxtaposition, writing $Si=S\cup\{i\}$ and $h(i)=h(\{i\})$. Fix the
direction of the inequality and collect all terms first. Define
\begin{equation}\label{eq:count}
 L_c(h)=\sum_{\varnothing\ne S\subseteq E} c_S h(S)\ \ge 0,
 \qquad
 \nu_+(c)=\#\{S: c_S>0,\ 2\le |S|\le m-2\}.
\end{equation}
We call singletons, complements of singletons and the full set
\emph{boundary sets}. For instance, on four labels the expansion
$h(AC)+h(BC)-h(C)-h(ABC)$ contributes two positive pairs if taken
alone. In a sum of such expressions a pair may cancel or have a large
coefficient. Only the sign of its final coefficient counts.

A \emph{polymatroid} is a table with $h(S)\le h(T)$ for $S\subseteq T$ and
\[
 h(S)+h(T)\ge h(S\cup T)+h(S\cap T).
\]
Write $\Gamma_E$ for this cone. A form valid throughout $\Gamma_E$ is
\emph{Shannon-type}. An entropy table has entries $H(X_i:i\in S)$ for
jointly distributed finite-valued random variables, in bits. The
closure $\cE_E$ of these tables is the closed convex cone of almost-entropic tables
\cite{mc43}. Entropy validity and validity on $\cE_E$ coincide by
continuity. A valid information inequality that fails on $\Gamma_E$ is
\emph{non-Shannon}. We consider only unconditional homogeneous linear
inequalities, except for a finite maximum in Proposition~\ref{prop:lp}.

A linear rank over a field $K$ has the form
$g(S)=\dim_K\sum_{i\in S}V_i$ for finite-dimensional subspaces of a common
space. Individual dimensions may be arbitrarily large. Both linear ranks
and entropy tables belong to $\Gamma_E$.

\begin{theorem}[Sharp positive support threshold]\label{thm:main}
Fix any field $K$. If $\nu_+(c)\le4$, the following assertions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $L_c$ is Shannon-type.
\item $L_c$ is valid on every entropy table.
\item $L_c$ is valid on every linear rank over $K$.
\end{enumerate}
For every $m\ge4$ the minimum of $\nu_+(c)$ over non-Shannon
inequalities is five. The same minimum holds for forms valid on all
linear ranks over $K$ but failing on some polymatroid. Both minima can
be attained with every label present. For $m\le3$ every form satisfies
the support hypothesis.
\end{theorem}

The transfer argument is short. Given a counterexample $h$,
seek a linear rank $g\ge h$ that agrees with $h$ wherever $c_S>0$.
Then
\[
 L_c(g)-L_c(h)=\sum_{c_S<0}c_S\bigl(g(S)-h(S)\bigr)\le0.
\]
Section~\ref{sec:interpolate} constructs such a rank for integral $h$,
allowing a common scaling over small fields. Section~\ref{sec:sharp}
explains how to use the construction for real data and why five terms
suffice for both separations.

\subsection{What happens at five?}
Use $A,B,C,D$ as labels and fix
\[
 \cP=\{AB,AC,AD,BC,BD\}.
\]
Here the conclusion concerns \emph{all} positive coefficients, including
any that might have occurred at boundary sets.
\begin{theorem}[A fixed set of five positive pairs]\label{thm:reduce}
Given a four-variable form $L$, a bounded number of exact arithmetic
operations and comparisons yields one of the following outcomes.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A counterexample to $L$ from a finite distribution defined by linear maps.
\item A certificate that $L$ is Shannon-type.
\item After relabeling, a form $L^\circ$ whose positive coefficients
occur exactly on $\cP$ and agree there with those of $L$. Then
$L-L^\circ$ is Shannon-type, and $L$ is entropy-valid if and only if
$L^\circ$ is entropy-valid.
\end{enumerate}
In case \textup{(iii)} integer coefficients remain integral. Every
non-Shannon extreme ray of
the cone of valid four-variable inequalities has this positive support
up to relabeling.
\end{theorem}

Case (iii) leaves one validity test. Even with the five positive
positions fixed, the corresponding closed sign cone of valid forms is
nonpolyhedral (Corollary~\ref{cor:pattern}).
Theorem~\ref{thm:budget} explains why the \emph{values} of the five
coefficients matter.

\needspace{19\baselineskip}
\subsection{Relation to earlier work}
Ingleton's inequality \cite{ingleton} and the Zhang--Yeung inequality
\cite{zhangyeung,dfz43} already give the upper bounds of five. On four
labels the matching lower bound follows from the classical cone
description \cite{ms42,hrsv43,mc43} and the one-pair repairs in
Proposition~\ref{prop:linear}. Theorem~\ref{thm:main} treats arbitrary
$m$ with unrestricted boundary coefficients. We explain in
Section~\ref{sec:related} how its qualitative part also follows from
the author's ordinary matroid interpolation theorem \cite{li} and
natural matroids \cite{natural}. The direct proof here gives an
explicit field-size bound depending only on $m$.

Nelson and van der Pol \cite[Lemma~2.2 and Claim~3.1.1]{nelsonpol39}
use representability with at most four nonbases in studying Ingleton
inequalities. Our four prescribed sets may have different sizes and
ranks and can overlap arbitrarily. Hannula's tractability result for
simple conditional expressions \cite[Corollary~14]{hannula38} restricts
conditioning sets. We count signs after expanding in joint coordinates.

Theorem~\ref{thm:reduce} uses Chan's balancing principle \cite{chan},
the four-variable decomposition and two almost-entropic shifts of
Mat\'u\v{s} and Csirmaz \cite{mc43}. The possible destinations of both
shifts were made explicit by Csirmaz \cite[slide~13]{geom}. Choosing
the destination of each shift by the smaller objective coefficient
gives the two minima in \eqref{eq:reduced}. We show that this choice
preserves validity in both directions and leaves the five positive pair
coefficients unchanged. The special form discussed by Dougherty, Freiling and Zeger
\cite[concluding discussion]{dfz43} concerns mutual information
coordinates.

\section{Matching four sets by subspaces}\label{sec:interpolate}

For tables on the same labels, write $g\ge h$ for coordinatewise
domination. A \emph{test} is a set on which equality is required.
Write
\[
 B_m=\binom{m-1}{\lfloor(m-1)/2\rfloor}\quad(m\ge1),
 \qquad B_0=1.
\]
For $m\ge1$, $B_m$ is the size of a largest antichain of subsets of
$m-1$ objects.

\begin{theorem}[Four prescribed sets]\label{thm:inter}
Let $h$ be an integral polymatroid on $E$ and prescribe arbitrary
sets $A_1,\ldots,A_4\subseteq E$. Over any field $K$ of size at least
$B_m$ there is a linear rank $g$ such that
\[
 g\ge h,\qquad g(S)=h(S)\quad
 \text{if $S$ is a test or a boundary set}.
\]
Over $\mathbb F_q$ the same conclusion holds for $sh$ in place of $h$
whenever $s\ge1$ is an integer and $q^s\ge B_m$.
The bound is sharp for $m=4$.
\end{theorem}

The proof allows the initial spaces to be too large and then shrinks
one space at a time. A label in at least three tests can be
contracted. Duality treats labels in at most one test. In the remaining
case every label misses two tests, so that the entire incidence pattern
fits onto the six edges of a tetrahedron.

\subsection{Three operations on ranks}

\begin{lemma}[Reducing the dimensions]\label{lem:trim}
Suppose the sum ranks of finite-dimensional subspaces $W_i$ dominate
an integral polymatroid $h$. Put $n=\#\{i:h(i)>0\}$. If $|K|\ge B_n$,
there are subspaces $V_i\subseteq W_i$ of dimensions $h(i)$ whose sum
ranks still dominate $h$. All previously attained equalities persist.
\end{lemma}
\begin{proof}
A label of rank zero has zero increment everywhere. Its space can be set
to zero and the label discarded. Work with the $n$ remaining labels.
Write $W_S=\sum_{j\in S}W_j$ and $r(S)=\dim W_S$ for the current spaces.
If an excess remains, take $i$ with $r(i)>h(i)$. We will replace $W_i$ by a hyperplane in it.

Only sets $Si$ with $i\notin S$ and $r(Si)=h(Si)$ need protection.
Every other set containing $i$ has at least one unit of slack and loses
at most one dimension. For a set needing protection,
\[
 \dim(W_i\cap W_S)=r(i)+r(S)-h(Si)
       \ge r(i)-h(i)>0.
\]
Choose a nonzero $v_S$ in this intersection for each inclusion-minimal
such $S$. These minimal sets form an antichain in the subsets of the
other $n-1$ labels, so there are at most $B_n$ of them by Sperner's
theorem \cite{sperner}. Indeed a random ordering has each $S$ as an
initial segment with probability $1/\binom{n-1}{|S|}$, and the events
are disjoint.

Choose $\phi\in W_i^*$ with $\phi(v_S)\ne0$ for every selected $v_S$. Each forbidden condition cuts out a proper hyperplane of $W_i^*$.
Finitely many cannot cover a vector space over an infinite field. Over
a field of size $Q$, at most $Q$ such hyperplanes in dimension $d\ge1$
cover at most $1+Q(Q^{d-1}-1)<Q^d$ points since they share zero.
If there are no conditions, choose any nonzero functional.

Replace $W_i$ by $\ker\phi$. For each minimal $S$,
$W_i=\ker\phi+K v_S$ before the replacement, so the sum with $W_S$ is
unchanged. Every set needing protection contains a minimal one and
therefore keeps its rank. Repeat until the total excess
$\sum_i(r(i)-h(i))$ reaches zero. Domination persists, and shrinking
spaces can never break an equality while domination holds.
\end{proof}

For each $i$ let $e_i(S)=\mathbf1_{\{i\in S\}}$ and write
\begin{equation}\label{eq:tight}
 p_i(h)=h(E)-h(E\setminus\{i\}),\qquad
 h_0=h-\sum_{i\in E}p_i(h)e_i.
\end{equation}
The marginal $p_i(h)$ is the least increment of $i$. Subtracting this
modular part preserves monotonicity and submodularity. The result is
\emph{tight}, meaning that all last marginals vanish. For tight data,
domination with the same total forces equality on complements of
singletons. Private summands $p_i(h)e_i$ are restored by direct sums
of spaces belonging only to $i$.

For integer capacities $w_i\ge h(i)$, set $w(S)=\sum_{i\in S}w_i$ and
\begin{equation}\label{eq:dual}
 h^\vee(S)=w(S)-h(E)+h(E\setminus S).
\end{equation}
This is a polymatroid with singleton ranks at most $w_i$.
Indeed complementation preserves submodularity, and the new increments
are capacities minus old increments. Dualizing twice with the same
capacities returns $h$. For a linear rank with these upper bounds, use
a matrix of spanning columns padded to $w_i$ columns per label.
Replace its row space by the orthogonal complement. If the row space is $V$, the
annihilator of the projection of $V^\perp$ to the columns of $S$ is
the subspace of $V$ supported on those columns. Its dimension is
$h(E)-h(E\setminus S)$ by projection to the remaining columns. This
gives \eqref{eq:dual}.

In particular, if a linear $g'\ge h^\vee$ has the correct total,
matches the complementary tests and respects the capacities, then
$(g')^\vee\ge h$ matches the original tests and total. When $w_i=h(i)$
its singleton ranks must be exact as well.

\subsection{The six edges}

Let $M$ be the edge set of $K_4$ with vertices $1,2,3,4$ and let
$T_i$ consist of the three edges avoiding $i$. Here an edge $ij$ is
one label, so $h(ij)$ denotes its singleton rank in this subsection.

\begin{lemma}[Four triangles]\label{lem:six}
Let $h$ be an integral polymatroid on $M$ with $n$ positive singleton
ranks. Over any field of size at least $B_n$ there is a dominating
linear rank with equality at the six singletons, the four
triangles $T_i$ and $M$.
\end{lemma}
\begin{proof}
The graph construction below adapts the four-star argument of
\cite[Lemma~7.2]{li}. Remove the private part and denote the resulting
tight table again by $h$. This cannot increase $n$.
Put $k=h(M)$ and $N=\sum_{ij\in M}h(ij)$.
For tight $h$ the dual with capacities $h(ij)$ is tight, has the same
singleton ranks and has total $N-k$. Complementing the four tests gives
stars, which the permutation taking each edge to the opposite edge
turns into triangles. We may therefore suppose $2k\le N$.

\paragraph{The numerical constraints.}
Put $d_i=k-h(T_i)$ and $t=\sum_i d_i-k$. For complementary pairs of
vertices $\{i,j\},\{a,b\}$, the triangles $T_a,T_b$ intersect in the
edge $ij$ and their union has full rank by tightness. Thus
\begin{equation}\label{eq:bound}
 h(ij)\le k-d_a-d_b=d_i+d_j-t,\qquad
 2k\le N\le 3(k-t).
\end{equation}
Indeed, summing the six edge bounds gives
$N\le3\sum_i d_i-6t=3(k-t)$. In particular
$3t\le k$.

Suppose $t>0$. Write $p_i^*=(t-d_i)_+$, $c_i^*=(d_i-t)_+$ and
$P=\sum_i p_i^*$, where $x_+=\max(x,0)$. We claim $P\le t$.
Let $B=\{i:d_i<t\}$. If $|B|\le1$, use $d_i\ge0$. If $B=\{i,j\}$,
then $d_i+d_j\ge t$ by \eqref{eq:bound}, so $P\le t$. Four deficits
are impossible since they would give $0<P=3t-k\le0$. If $B$ omits just $a$, put $s=\sum_{i\in B}d_i$.
Then
\[
 s-t=h(T_a)\le\sum_{ij\in T_a}h(ij)\le 2s-3t.
\]
Hence $s\ge2t$ and $P=3t-s\le t$.

\paragraph{Building the spaces.}
A vertex summand at $i$ assigns one common line to every edge incident
with $i$ and zero to the other edges. A graph summand on a vertex set
$U$ assigns the line spanned by the difference of the two coordinate
vectors to each edge inside $U$, and zero elsewhere. Its rank on a set
of edges is the size of a spanning forest of the retained graph.
This follows by independence on a forest and telescoping along paths,
over any field. Use independent ambient spaces for different summands.

If $t\le0$, take $-t$ lines common to all six edges and $d_i$ vertex
summands at each $i$. If $t>0$, take
\begin{itemize}
\item $t-P$ graph summands on all four vertices,
\item $p_i^*$ graph summands on the three vertices other than $i$, for each $i$,
\item $c_i^*$ vertex summands at each $i$.
\end{itemize}
In the latter case their total rank is
$3(t-P)+2P+\sum_i c_i^*=k$.

\paragraph{Checking every edge set.}
Let $r$ be the constructed rank and let $J$ be the endpoints of a
nonempty edge set $F$. For $t\le0$ one always has
\begin{equation}\label{eq:formula}
 r(F)=\sum_{i\in J}d_i-t.
\end{equation}
For $t>0$ the same formula holds when $F$ is connected on $J$ and no
vertex with $p_i^*>0$ is a cut vertex. In fact each full graph contributes
$|J|-1$, and deleting $i$ in a graph summand reduces this by exactly
$\mathbf1_{\{i\in J\}}$. A lone remaining vertex contributes zero.
The sum of the graph ranks and the vertex ranks is
$t(|J|-1)+\sum_{i\in J}(c_i^*-p_i^*)=\sum_{i\in J}d_i-t$.

For $|J|=2$ this formula dominates $h(F)$ by \eqref{eq:bound}. For
$|J|=3$ it equals the rank of the containing triangle, and for $|J|=4$
it equals $k$. In particular all triangles and the full set are exact.
For the remaining cases $t>0$. Split a disconnected $F$ into components,
or split at a cut vertex $i$ with $p_i^*>0$ into two nonempty edge sets
meeting only at $i$. Each graph rank is additive across the split since
no cycle crosses it. The vertex ranks are additive too, since at a
shared vertex $c_i^*=0$. Induction on $|F|$ and subadditivity of $h$
give $r(F)\ge h(F)$ in every case. Apply Lemma~\ref{lem:trim}, undo any
duality and permutation, and restore the private part.
\end{proof}

\subsection{From six edges to arbitrary labels}

\begin{proof}[Proof of Theorem~\ref{thm:inter}]
Work first over a field of size at least $B_m$. The numbers $B_m$ are
nondecreasing. For induction on $|E|$ we require
equality on the tests, the singletons and the total, for arbitrary
integral polymatroids. The empty ground set is immediate. Repetitions
and empty tests are allowed.

\paragraph{A label in at least three tests.}
Contract such a label $x$, setting
$r(S)=h(Sx)-h(x)$ on $E\setminus\{x\}$. Use induction for $r$ with the
four tests obtained by removing $x$ from each test. Call the resulting
spaces $V_i$ and their rank $g'$. Let $D$ be the one test avoiding
$x$, or $\varnothing$ if there is none. In a new direct summand $Z$
of dimension $h(x)$ choose $Z_0$ of dimension $h(D)-r(D)$, which lies
between $0$ and $h(x)$. Use
\[
 W_x=Z,\qquad W_i=V_i\oplus Z_0\quad(i\in D),\qquad
 W_i=V_i\oplus Z\quad(i\ne x,\ i\notin D).
\]
A set $S$ containing $x$ has new rank $g'(S\setminus\{x\})+h(x)$,
at least $h(S)$ and exact on the required tests and the full set.
A set avoiding $x$ but meeting the complement of $D$ has the same
rank as $Sx$. For $\varnothing\ne S\subseteq D$, use
\[
 h(S)-r(S)\le h(D)-r(D)
\]
by diminishing returns of $x$. This gives domination and equality at
$D$. Apply Lemma~\ref{lem:trim}.

\paragraph{A label in at most one test.}
Apply the preceding construction to $h^\vee$ with $w_i=h(i)$ and the
four complementary tests. It only invokes induction on a smaller ground
set. The resulting rank has singleton ranks $h^\vee(i)\le w_i$.
Dualize back by \eqref{eq:dual}.

\paragraph{Every label in two tests.}
Partition the labels into six classes $B_{ij}$ according to the two
tests $i,j$ they miss. The rank
$\widehat h(F)=h(\bigcup_{ij\in F} B_{ij})$ is a polymatroid on $M$
and each original test is a union corresponding to $T_i$.
At most $m$ classes are nonempty. Hence the number $n$ of edges of
positive rank is at most $m$, even if $m<6$. Apply Lemma~\ref{lem:six}
using $B_n\le B_m$. Give each label the whole space of its class.
Empty classes have rank zero. For an arbitrary set of labels the
union of the classes it meets contains it, giving domination.
The tests and the total are unions of classes and hence exact.
Lemma~\ref{lem:trim} finishes the induction.

Apply the proved assertion to $h_0$ in \eqref{eq:tight} and restore
the private part. This also gives the required equalities on
complements of singletons. Finally, for a prescribed finite $K$
work over its extension of degree $s$ as in the statement. Restriction
of scalars to $K$ multiplies all dimensions by $s$. Sharpness at four
labels follows from Remark~\ref{rem:small} below.
\end{proof}

\begin{corollary}\label{cor:real}
For any real polymatroid and any field $K$ the conclusion of
Theorem~\ref{thm:inter} holds at the original scale with $g$ in the
real conic hull of linear ranks over $K$.
\end{corollary}
\begin{proof}
The rational polyhedral cone $\Gamma_E$ is generated by integral polymatroids.
For each generator take a witness with the same tests and divide by
its scaling factor. Use the same nonnegative combination as for $h$.
\end{proof}

\begin{remark}\label{rem:small}
For $m\ge3$, take $h(S)=\min(2,|S|)$. Even without interior tests,
a witness for $sh$ over $\F_q$ needs $m$ subspaces of dimension $s$ in
dimension $2s$, any two intersecting trivially. Counting nonzero
vectors gives $m(q^s-1)\le q^{2s}-1$, so $q^s\ge m-1$ is necessary.
For this example it is also sufficient by taking distinct lines in
$\F_{q^s}^2$ and restricting scalars. At $m=4$ this matches $B_4=3$,
so the uniform field-size bound is exact there. We do not assert
optimality for larger $m$.
\end{remark}

\subsection{Relation to ordinary matroid interpolation}\label{sec:related}

The qualitative result has a short alternative derivation. For the
tight part $h_0$ in \eqref{eq:tight}, take its natural matroid
\cite[Section~2]{natural} on disjoint blocks $X_i$ of size $h_0(i)$.
Writing $X_S=\bigcup_{i\in S}X_i$, its rank satisfies
$r(X_S)=h_0(S)$. Apply \cite[Theorem~1.1]{li} to the four sets
$X_{A_j}$ over an infinite field. The resulting representation
dominates $r$ with the same total and four test ranks. Taking spans
within the blocks fixes singleton ranks by the block sizes and
complements of singletons by tightness. Restore the private part.

For a finite base field one can work over its algebraic closure and
descend the finitely many matrix entries to a finite extension. The
explicit field bound in the ordinary matroid argument depends on the
expanded size $\sum_i h_0(i)$. Lemma~\ref{lem:trim} instead counts
minimal sets of labels, which gives the uniform sufficient degree
$\max\{1,\lceil\log_q B_m\rceil\}$ independently of the singleton ranks.

\needspace{12\baselineskip}
\section{The threshold and its witnesses}\label{sec:sharp}

\subsection{Why four terms cannot separate}

\begin{proof}[Proof of the equivalence in Theorem~\ref{thm:main}]
Suppose $L_c(h)<0$ for some $h\in\Gamma_E$. The polymatroid cone is
defined by finitely many homogeneous rational linear inequalities.
It is generated by integral rays, so there is an integral counterexample,
even when $c$ is real. Use it as $h$. Prescribe as tests the interior
sets with positive coefficients, padding by empty sets if necessary.
Theorem~\ref{thm:inter} gives, over the chosen $K$, a rank $g\ge s h$
with equality at all positive coordinates, where $s=1$ for infinite $K$.
Every negative term can only decrease relative to $sh$, so
$L_c(g)\le s L_c(h)<0$. This refutes linear validity over each prescribed field.

To refute entropy validity use the same construction over $\F_2$.
Choose a uniform linear functional on the ambient space and let each
variable report its values on a basis of the corresponding subspace.
For every $S$ the joint output is uniform on an image of dimension
$g(S)$, so its entropy in bits is $g(S)$. The implications from
Shannon validity follow from the polymatroid axioms.
\end{proof}

\subsection{Two different separations with five positive pairs}

For distinct $i,j$ outside $S$ use the linear forms
\[
 [ij\mid S]=h(iS)+h(jS)-h(S)-h(ijS),\qquad [ij]=[ij\mid\varnothing].
\]
On entropy tables these are conditional and ordinary mutual information.
On $J=\{A,B,C,D\}$ put
\begin{align}
 \Ing &=[AB\mid C]+[AB\mid D]+[CD]-[AB], \label{eq:ing}\\
 Z &=\Ing+[AB\mid C]+[AC\mid B]+[BC\mid A].\label{eq:zy}
\end{align}
The Ingleton inequality $\Ing\ge0$ holds for linear ranks
\cite{ingleton}. Indeed, put $W=V_A\cap V_B$. Then $[AB]=\dim W$ and
$[AB\mid C]\ge\dim W-\dim(W\cap V_C)$ by quotienting by $V_C$.
The analogous bound for $D$ and
$\dim(W\cap V_C)+\dim(W\cap V_D)\le\dim W+[CD]$ give the result.
The inequality $Z\ge0$ is the Zhang--Yeung information inequality
\cite{zhangyeung,dfz43}. In the following display each set stands for
its rank. All coefficients not displayed are zero.
\begin{equation}\label{eq:two}
\begin{array}{c@{\quad}l@{\quad}l}
\toprule
 &\text{Positive side}&\text{Subtracted side}\\
\midrule
 \Ing&AB+AC+AD+BC+BD&A+B+CD+ABC+ABD\\
 Z&3AB+3AC+AD+3BC+BD&2A+2B+C+CD+4ABC+ABD\\
\bottomrule
\end{array}
\end{equation}

\begin{proof}[Proof of sharpness in Theorem~\ref{thm:main}]
Consider the table $v$ with singleton ranks two, pair ranks three except
$v(CD)=4$, and all triple and total ranks four. To check diminishing
returns, the first increment of a label is two. Over a singleton the
increment is one or two, over a pair it is zero or one, and over a
triple it is zero. Thus $v$ is a polymatroid. Evaluating the two sides of
\eqref{eq:two} gives $15<16$ for $\Ing$ and $33<34$ for $Z$.

For $m>4$, partition $E$ into four nonempty blocks $B_i$. Replace each
label in the inequality by its whole block. Grouping variables or taking
sums of spaces preserves the respective validity. A counterexample is
$h(S)=v(\{i:S\cap B_i\ne\varnothing\})$. This is submodular because the
map to met blocks preserves unions and sends intersections into the
intersection of the images. The five positive coordinates are distinct
unions of two blocks, each of size between $2$ and $m-2$.
\end{proof}

\begin{example}[Why Ingleton alone is insufficient]\label{ex:coins}
Use the example of \cite[p.~457]{hrsv43}, up to complementing bits.
Take independent fair bits $C,D$ and put $A=C\wedge D$, $B=C\vee D$.
Given either input, one output is constant. Hence both conditional
terms in \eqref{eq:ing} vanish, as does $[CD]$. But $[AB]>0$ because
$\Pr(A=1,B=0)=0$ while both marginal events have positive probability.
Thus $\Ing<0$ for this entropy table.
\end{example}

\needspace{11\baselineskip}
\subsection{A bounded linear program under a stronger hypothesis}

\begin{proposition}\label{prop:lp}
Let $L_1,\ldots,L_a$ be finitely many homogeneous linear forms whose
positive interior coordinates lie in a common list of at most four
sets. The inequality $\max_j L_j(h)\ge0$ has the same validity on the
three classes in Theorem~\ref{thm:main}.

If, more restrictively, a common list of at most four sets contains
\emph{all} positive coordinates other than $E$, then for rational
coefficients a counterexample can be detected by a linear feasibility
problem with at most $168$ rank variables.
\end{proposition}
\begin{proof}
Simultaneous strict violations persist at a rational polymatroid by
density and hence at an integral one after scaling. The interpolation
argument applies to all forms at once.

Under the stronger hypothesis, pad the list to $A_1,\ldots,A_4$. Order the occurring patterns
$s(i)=\{j:i\in A_j\}$ by inclusion. Write $\cU$ for the upper sets of
this poset. Let $C(S)$ be the upward closure of $\{s(i):i\in S\}$ and
$E_U=\{i:s(i)\in U\}$. Then $S\subseteq E_{C(S)}$, with equality for
each $A_j$ and for $E$. For any counterexample $h$ the table
$z(U)=h(E_U)$ is normalized, monotone and submodular on $\cU$, and
$h'(S)=z(C(S))$ preserves all violations. Indeed $h'\ge h$ with
equality on every possible positive coordinate. Conversely such a $z$ always
gives a polymatroid $h'$ since $C$ preserves unions and
$C(S\cap T)\subseteq C(S)\cap C(T)$. Impose those conditions on $z$
and $L_j(h')\le-1$ for every $j$, using homogeneity.
Each upper set extends by upward closure to the full Boolean lattice on
four elements and is recovered by restriction. That lattice has $168$
upper sets, as one can check by scanning its $2^{16}$ subfamilies.
\end{proof}
The number $168$ bounds the size of this formulation. No claim of
optimality for the number of variables is needed.

\section{Four variables in explicit coordinates}\label{sec:four}

We now work on $J=\{A,B,C,D\}$. An orientation of \eqref{eq:ing} is
specified by the exceptional pair, here $CD$. There are six orientations.
We recall the two pieces of four-variable geometry used below. Both
are classical. Giving the coordinates makes the reduction executable.

\subsection{The linear region}
Write $u_{T,k}(S)=\min(k,|S\cap T|)$, $u_T=u_{T,1}$, $q_T=u_{T,2}$
and $U_k=u_{J,k}$. Let $b_P$ be the rank on four nonloops of rank two
with just one parallel pair $P$. Also put
$a_{i,k}(S)=\min(k,|S|+\mathbf1_{\{i\in S\}})$.
By the four-variable rank cone description \cite[Theorem~5 and
Fig.~5]{hrsv43}, the subcone of $\Gamma_J$ satisfying all six Ingleton
inequalities is generated by the four private ranks $e_i$ and the
$31$ tight ranks listed below.
\begin{equation}\label{eq:linear}
\begin{array}{lr}
\toprule
\text{Tight ranks}&\text{Number}\\
\midrule
 u_{T,k},\quad 2\le |T|\le4,\quad 1\le k<|T| &17\\
 b_P,\quad |P|=2&6\\
 a_{i,k},\quad i\in J,\quad k=2,3 &8\\
\bottomrule
\end{array}
\end{equation}
All have representations over $\F_3$. The uniform ranks need at most
four lines, with four distinct lines available in a plane and a basis
plus its sum available in dimension three. For $b_P$ repeat one of
three distinct lines in a plane. For $a_{i,2}$ use the whole plane
at $i$ and three distinct lines elsewhere. For $a_{i,3}$ use the three
coordinate lines elsewhere and the plane $x_1+x_2+x_3=0$ at $i$.
Thus a negative evaluation on this list or on a private rank gives a
finite entropy counterexample by the construction of
Section~\ref{sec:sharp}, now with factor $\log_2 3$.

\needspace{17\baselineskip}
\subsection{When an Ingleton inequality fails}
In the orientation with exceptional pair $CD$, the decomposition of
Mat\'u\v{s}--Studen\'y and Mat\'u\v{s}--Csirmaz \cite{ms42,mc43} reads
\begin{equation}\label{eq:chamber}
 h=-\Ing(h)v+\sum_{j=1}^{10}z_j(h)R_j+\sum_{i\in J}p_i(h)e_i .
\end{equation}
The ten ranks $R_j$ and their dual forms are paired below.
\begin{equation}\label{eq:dualbasis}
\begin{array}{c|cc@{\qquad}c|cc}
\toprule
 j & R_j & z_j & j & R_j & z_j\\
\midrule
 1&u_{BD}&[BD\mid A]& 6&u_{ABC}&[AB\mid D]\\
 2&u_{BC}&[BC\mid A]& 7&q_{ACD}&[CD\mid A]\\
 3&u_{AD}&[AD\mid B]& 8&q_{BCD}&[CD\mid B]\\
 4&u_{AC}&[AC\mid B]& 9&U_1&[CD]\\
 5&u_{ABD}&[AB\mid C]&10&U_3&[AB\mid CD]\\
\bottomrule
\end{array}
\end{equation}
Evaluating $(-\Ing,z_1,\ldots,z_{10},p_A,\ldots,p_D)$ on
$v,R_1,\ldots,R_{10},e_A,\ldots,e_D$ gives the identity matrix.
Hence \eqref{eq:chamber} holds for every normalized real table.
For instance $[AB\mid C]$ on $u_{ABD}$ is $1+1-0-1=1$, and all the
other basis functionals vanish there.
Likewise $v$ has $\Ing(v)=-1$ and all other coordinates in this
basis zero. If $h\in\Gamma_J$ and $\Ing(h)\le0$, every coefficient in
\eqref{eq:chamber} is nonnegative. Each other Ingleton orientation is
equal to $1$ on $v$ by \eqref{eq:two} and nonnegative on the remaining
summands by linear representability. Hence there is at most one violated
orientation. In particular \eqref{eq:linear}, the four private ranks
and the six relabelings of $v$ together generate $\Gamma_J$.

This also explains the special case $m=4$ of Theorem~\ref{thm:main}.
Once the $35$ linear tests pass, a failure on $\Gamma_J$ must occur
at some relabeling of $v$. Use that labeling. With at most four positive pairs, some pair
in $\cP$ has nonpositive coefficient. Increasing that pair alone by
one leaves a strict violation on a sum of linear ranks representable
over any field by Proposition~\ref{prop:linear}, a contradiction.
For an arbitrary fixed base field the initial $35$ tests are legitimate
as well. The displayed constructions work in every field of size
at least three. Over $\F_2$ use $\F_4$ and restrict scalars, doubling
the ranks.

\section{Reduction to the five positive pairs}\label{sec:reduce}

Test $L$ first on the $35$ linear ranks and then on the six versions
of $v$. A negative linear test gives outcome (i) of
Theorem~\ref{thm:reduce}. If all $41$ tests are nonnegative, the cone
description gives outcome (ii). Otherwise relabel so that $L(v)=-d<0$.
Formula~\eqref{eq:chamber} now gives
\begin{equation}\label{eq:objective}
 L=d\Ing+\sum_{j=1}^{10}c_j z_j+\sum_{i\in J}\beta_i p_i,\quad
 c_j=L(R_j)\ge0,\quad\beta_i=L(e_i)\ge0.
\end{equation}
No other version of $v$ can have negative value, since $\Ing$ is
nonnegative there. In this section the $c_j$ denote basis coefficients.
We use $\ell_S$ for coefficients in joint entropy coordinates.

Set
\begin{align}
 c'_9&=\min(c_9,c_5,c_6),&
 c'_{10}&=\min(c_{10},c_7,c_8),\nonumber\\
 L^\circ&=d\Ing+\sum_{j=1}^{8}c_jz_j+c'_9z_9+c'_{10}z_{10}.
 \label{eq:reduced}
\end{align}
The difference has an explicit Shannon certificate,
\[
 L-L^\circ=\sum_{i\in J}\beta_i p_i+
 (c_9-c'_9)z_9+(c_{10}-c'_{10})z_{10}.
\]
Removing the first sum implements the balancing step of \cite{chan,mc43}. To prove the converse
direction of validity we must show that every violation of the smaller
form gives a violation of the original one.

\subsection{Where the positive coefficients occur}

The table gives all fifteen coefficients of $L^\circ$. In the left
column they coincide with those of $L$. Indeed, none of the forms
$p_i,z_9,z_{10}$ in the difference involves these five pairs.
{\small
\begin{equation}\label{eq:five}
\begin{array}{@{}ll@{\qquad}ll@{\qquad}ll@{}}
\toprule
\multicolumn{2}{c}{\text{Positive in both forms}}&
\multicolumn{4}{c}{\text{Nonpositive in }L^\circ}\\
\cmidrule(r){1-2}\cmidrule(l){3-6}
 AB&d+c_1+c_2+c_3+c_4 & A&-d-c_1-c_2-c_7 & C&c'_9-c_5\\
 AC&d+c_2+c_5+c_7 & B&-d-c_3-c_4-c_8 & D&c'_9-c_6\\
 AD&d+c_1+c_6+c_7 & ABC&-d-c_2-c_4-c_5 & ACD&c'_{10}-c_7\\
 BC&d+c_4+c_5+c_8 & ABD&-d-c_1-c_3-c_6 & BCD&c'_{10}-c_8\\
 BD&d+c_3+c_6+c_8 & CD&-d-c'_9-c'_{10} & J&-c'_{10}\\
\bottomrule
\end{array}
\end{equation}}
The two minima ensure the required signs at $C,D,ACD,BCD$.
Each positive coefficient is at least $d$. Neither minimum is
required to be zero.

\subsection{Moving a counterexample}

\begin{lemma}\label{lem:move}
For $L$ in \eqref{eq:objective} and $h\in\cE_J$ with $\Ing(h)<0$,
there is a $\widetilde h\in\cE_J$
with $L(\widetilde h)=L^\circ(h)$.
\end{lemma}
\begin{proof}
Remove the private part by \eqref{eq:tight}. The tight part is almost
entropic by \cite[Theorem~1]{mc43}. This preserves $\Ing$ and all $z_j$.
On the resulting tight table we use the two shifts of
\cite[Theorem~4]{mc43}. We give the details to track which coordinates
move. In the following steps $h$ denotes the current table.

\paragraph{First minimum.}
If $c'_9=c_9$, leave the table unchanged. Otherwise choose a minimizing
index in $\{5,6\}$. For index $5$ replace the summand $z_9(h)U_1$
in \eqref{eq:chamber} by $z_9(h)u_{ABD}$. This lowers only $h(C)$.
To see why it preserves almost-entropicity, put $r=h(C)-z_9(h)$.
For every nonempty $S$ avoiding $C$ the marginal of $C$ is at most $r$,
since the $U_1$ summand contributes zero there and the remaining sum
is a polymatroid. The singleton cap
$h(SC)\mapsto\min\{h(SC),h(S)+r\}$ therefore has exactly the claimed
effect. This convolution with a modular rank preserves almost-entropicity
\cite[Corollary~1 and proof of Theorem~4]{mc43}.
Interchange $C,D$ for index $6$.

\paragraph{Second minimum.}
If $c'_{10}=c_{10}$ no further change is needed. Otherwise choose a
minimizing index in $\{7,8\}$. For index $7$ replace $tU_3$ by
$tq_{ACD}$, where $t=z_{10}(h)$. Use the principal contraction
\[
 h'(S)=\min\{h(S),h(SB)-t\}.
\]
For sets avoiding $B$ of size at most two the marginal of $B$ is at
least $t$ by the $U_3$ summand. In particular $0\le t\le h(B)$.
The marginal over $ACD$ is zero by tightness. Exactly the sets containing
$B$ and the triple $ACD$ lose $t$, as required. This operation preserves
almost-entropicity by \cite[Lemma~3]{mc43}. Interchange $A,B$ for index $8$.

Both replacements preserve tightness. The first transfers the
$z_9$ coordinate to $z_5$ or $z_6$, the second the $z_{10}$ coordinate
to $z_7$ or $z_8$. Their coordinates are disjoint and $\Ing$ stays
unchanged. Each moved coefficient of the table is evaluated
at the chosen minimum in the objective. Thus $L(\widetilde h)=L^\circ(h)$ for the
original $h$. The two forms need not agree at the same table.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:reduce}]
Any violation of $L^\circ$ on $\cE_J$ has $\Ing(h)<0$ by
\eqref{eq:reduced}. Lemma~\ref{lem:move} transfers it to $L$. A strict
violation on the closure implies one on a finite entropy table by
continuity. In the other direction use $L-L^\circ\ge0$ on $\Gamma_J$.
All formulas require only a fixed list of integer linear operations
and comparisons. If $L$ generates a non-Shannon extreme ray, the
decomposition $L=L^\circ+(L-L^\circ)$ into valid forms forces the
Shannon summand to vanish. This proves the last assertion.
\end{proof}

\begin{example}
Take $L=Z+3[CD]+2[AB\mid CD]+p_A$.
Here $Z=\Ing+z_5+z_4+z_2$. Both minima vanish, and $L^\circ=Z$.
The original coefficient of $D$ is $3$ and that of $ACD$ is $2$.
Both disappear, while the five positive pair coefficients remain
$3,3,1,3,1$ in the order $AB,AC,AD,BC,BD$.
\end{example}

\needspace{12\baselineskip}
\subsection{A consequence for the geometry of valid forms}

Write $C^*=\{L:L(h)\ge0\text{ for all }h\in C\}$ for the positive dual.
Let $D_{\cP}$ consist of entropy-valid forms with coefficients
nonnegative on $\cP$ and nonpositive elsewhere.
\begin{corollary}\label{cor:pattern}
The closed cone $D_{\cP}$ is nonpolyhedral.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:reduce} gives the exact sum
\begin{equation}\label{eq:sum}
 \cE_J^*=\Gamma_J^*+\sum_{\sigma}D_{\sigma\cP},
\end{equation}
where $\sigma$ runs over representatives for the six possible omitted
pairs. Indeed every valid form needs at most one term besides a Shannon
form. The reverse inclusion holds by addition. If $D_{\cP}$ were
polyhedral, the entire right side would be polyhedral and so would
its dual $\cE_J$. This contradicts Mat\'u\v{s}'s theorem \cite{matus43}.
\end{proof}

\begin{remark}
Taking the non-semialgebraicity theorem for the closed four-variable
entropy cone from Csirmaz's preprint \cite[Sections~4--6]{recent}, which
credits Takahashi, the same argument gives non-semialgebraicity of
$D_{\cP}$. Indeed finite sums of
semialgebraic sets and taking positive duals preserve semialgebraicity
by quantifier elimination over the reals. Apply \eqref{eq:sum} and the
bipolar theorem. The argument also applies to the set requiring
\emph{strictly} positive coefficients on $\cP$, since adjoining the
zero form to each such set still gives \eqref{eq:sum}. This observation
is independent of the proofs of both main theorems.
\end{remark}

\section{Five separate error bounds}\label{sec:box}

Fix $h\in\Gamma_J$. If all six Ingleton values are nonnegative,
$h\in\cE_J$ by the linear generators and the cone property. Otherwise
choose the unique violating orientation, so that $\Ing(h)=-a<0$.
Suppose we may increase entries of $h$ and can tolerate an increase of
at most $b_S\ge0$ at each $S\in\cP$. Would allowing increases at other
sets help?

Here a \emph{reduced form} in this orientation means the expression
in \eqref{eq:reduced} with parameters satisfying
\[
 d>0,\quad c_1,\ldots,c_8\ge0,\qquad
 0\le c'_9\le\min(c_5,c_6),\quad
 0\le c'_{10}\le\min(c_7,c_8).
\]
These are exactly the possible outputs in case (iii) of
Theorem~\ref{thm:reduce}, since a reduced form is fixed by the reduction.

\begin{theorem}[Exact error criterion]\label{thm:budget}
Let $h\in\Gamma_J$ satisfy $\Ing(h)=-a<0$ and let $b_S\ge0$ for each
$S\in\cP$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some $g\in\cE_J$ dominates $h$ with $g(S)-h(S)\le b_S$ on $\cP$.
\item Such a $g$ exists with $g(S)=h(S)$ for every $S\notin\cP$.
\item For every entropy-valid reduced form $F$
in this orientation, with joint coefficients $\ell_S$,
\begin{equation}\label{eq:budget}
 F(h)+\sum_{S\in\cP}\ell_S b_S\ge0.
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Clearly (ii) implies (i). In (i), the sign pattern gives
$0\le F(g)\le F(h)+\sum_{S\in\cP}\ell_S b_S$, proving (iii).

If (ii) fails, the compact box
\[
 B=\{h+x:0\le x_S\le b_S\ (S\in\cP),\quad x_S=0\ (S\notin\cP)\}
\]
is disjoint from the closed convex cone $\cE_J$. Strong separation and
homogeneity give a form $L\in\cE_J^*$ with coefficients $\lambda_S$
such that
\[
 \max_{y\in B}L(y)=L(h)+\sum_{S\in\cP}\max(\lambda_S,0)b_S<0.
\]
Since $L(h)<0$, expansion \eqref{eq:chamber} at $h$ forces $L(v)<0$
in this very orientation. Hence $L^\circ$ is valid, has the same five
positive coefficients there, and $L^\circ(h)\le L(h)$. This contradicts
\eqref{eq:budget} with $F=L^\circ$.
\end{proof}

\subsection{Comparison with the linear rank cone}
For the real cone generated by linear ranks the criterion simplifies
to a single test. Write $\delta_S$ for the table equal to one at $S$
and zero elsewhere.

\begin{proposition}\label{prop:linear}
If $\cE_J$ in Theorem~\ref{thm:budget}\textup{(i),(ii)} is replaced by
the real conic hull of linear ranks over a prescribed field $K$, both
conditions are equivalent to
\[
 \sum_{S\in\cP} b_S\ge a.
\]
In particular the least common allowance is $a/5$.
\end{proposition}
\begin{proof}
For any witness in (i), Ingleton and \eqref{eq:two} give
$0\le\Ing(g)\le-a+\sum_{S\in\cP}b_S$. For sufficiency use
\[
 v+\delta_{AB}=R_1+R_2+R_3+R_4,\qquad
 v+\delta_{AC}=R_2+R_5+R_7 .
\]
Swapping $A,B$ or $C,D$ gives the other three. Each $R_j$ is
representable over every field. In particular, $R_7$ and $R_8$ need
just three distinct lines in a plane. Choose $0\le t_S\le b_S$ with
$\sum t_S=a$. Replace $av$ in \eqref{eq:chamber} by
$\sum_{S\in\cP}t_S(v+\delta_S)$. This increases precisely the selected
coordinates by the allocated amounts and proves (ii).
\end{proof}

\subsection{A strict difference between the two error bounds}

\begin{example}[The exceptional table]\label{ex:gap}
For $v$ let $\tau$ be the least common allowance for the closed entropy
cone in Theorem~\ref{thm:budget}. The minimum exists by (ii) and
closedness, since only five entries may change in the bounded box
with allowance $1/5$. We have
\begin{equation}\label{eq:gap}
 \frac1{11}\le\tau\le
 \frac{2-\log_2 3}{3\log_2 3-2}
 \simeq 0.150655 < \frac15.
\end{equation}
The linear rank cone requires exactly $1/5$ by
Proposition~\ref{prop:linear}. The lower bound on $\tau$ follows from
$Z(v)=-1$ and the sum $11$ of the positive coefficients of $Z$.

For the upper bound use the four-atom family in
\cite[Example~1]{mc43}. Retain $A=C\wedge D$, $B=C\vee D$ from
Example~\ref{ex:coins}, but now give $CD$ the probabilities
$(1/3,1/6,1/6,1/3)$ on $00,01,10,11$. Let $w$ be its entropy table
and put $x=\log_2 3$. Its entries are
\[
\begin{array}{c|ccccc}
 S&A,B&C,D&AB&AC,AD,BC,BD&CD,\ |S|\ge3\\
 \hline
 w(S)&x-2/3&1&x&2/3+x/2&x+1/3 .
\end{array}
\]
For instance $AB$ has three equally likely values, and each triple
determines both inputs. Put $\eta=2x-3$, $r=1-x/2$ and $u=5/3-x$.
Then $\eta>0$, $0<u<r$ by $3/2<x<5/3$, and substitution yields
\[
 \Ing(w)=-\eta,\qquad
 (z_1,\ldots,z_{10})(w)=(r,r,r,r,0,0,u,u,u,0).
\]
Every entropy-valid reduced form $F$ must satisfy
\[
 0\le F(w)=-d\eta+r\sum_{j=1}^4c_j+u(c_7+c_8+c'_9)
       \le -d\eta+r\sum_{j=1}^8c_j ,
\]
where $c'_9\le c_5$. Now $F(v)=-d$ and by \eqref{eq:five}
\[
 \sum_{S\in\cP}\ell_S=5d+2\sum_{j=1}^8c_j
       \ge d(5+2\eta/r).
\]
Consequently $b_S=r/(5r+2\eta)$ satisfies \eqref{eq:budget} for
every such $F$. This proves \eqref{eq:gap}. The table $w$ tests the
dual inequalities. The existence of the almost-entropic dominator
follows from Theorem~\ref{thm:budget}. The exact value of $\tau$ is left open.
\end{example}

\subsection{An explicit witness at the upper bound}
We can also realize all five increases simultaneously in the closed cone.
Let $b=r/(5r+2\eta)$ and use the first shift of Lemma~\ref{lem:move}
to move the $z_9$ coordinate of $w$ to $z_5$, obtaining $w'$. The
table $w$ is tight and the shifted table has $z_9=z_{10}=0$ and
$z_j(w')\le r$ for $1\le j\le8$. With $\lambda=2b/r$, identity
\eqref{eq:chamber} gives
\begin{equation}\label{eq:primal}
 v+b\sum_{S\in\cP}\delta_S
   =\lambda w'+\sum_{j=1}^8 \bigl(2b-\lambda z_j(w')\bigr)R_j .
\end{equation}
Indeed both sides have coefficient $1-5b=\lambda\eta$ at $v$ and
coefficient $2b$ at each of $R_1,\ldots,R_8$, with all others zero.
All weights in \eqref{eq:primal} are nonnegative, so the right side is almost
entropic by closure under conic combinations.

\section{Scope and verification}\label{sec:end}

The count in \eqref{eq:count} concerns coefficients in joint coordinates,
with the inequality directed as written. The interpolation theorem
explains why adding labels or allowing arbitrary boundary terms cannot
lower the threshold. At the threshold the four-variable reduction
preserves the sizes of the five coefficients, which is what makes
different error allowances possible. Both the reduction and the error
criterion use the closed entropy cone. A boundary point supplied by the
criterion need not come with a finite distribution attaining it.

The source includes a self-contained Python check after the end of the
document. It tests the six-edge construction for $0\le k\le 16$,
checks the upper-set count, reconstructs the tight linear rays by exact
half-space intersection and checks the dual coordinates, signs and
single-pair identities. It checks the shrinking procedure on planes over $\F_2$ and $\F_3$,
constructs the $35$ ternary ranks by elimination and verifies the
four-atom calculation in Example~\ref{ex:gap} using exact coefficients
of $1$ and $\log_2 3$. These checks complement the general proofs.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\end{document}